\documentclass[11pt]{article}
\usepackage[letterpaper,textwidth=6.32in,textheight=9.30in,centering,footskip=30pt]{geometry}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage{xcolor}
\definecolor{ink}{RGB}{21,66,93}
\usepackage[unicode,colorlinks,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={The product of membrane and buckling eigenvalues at the same index},
 pdfauthor={Peiwei Wu and Qian Peng}}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}

\newcommand{\dd}{\mathrm d}
\newcommand{\eps}{\varepsilon}
\newcommand{\om}{\Omega}
\newcommand{\la}{\lambda}
\newcommand{\La}{\Lambda}
\newcommand{\sg}{\sigma}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{\emph{#2}}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}

\title{\bfseries\LARGE The product of membrane and buckling\\ eigenvalues at the same index}
\author{Peiwei Wu \and Qian Peng\thanks{Corresponding author. \href{mailto:qianpeng@student.unimelb.edu.au}{qianpeng@student.unimelb.edu.au}.}}
\date{December 25, 2026}
\begin{document}
\maketitle
\begin{abstract}
Let $\lambda_j$, $\sigma_j$ and $\Lambda_j$ be the Dirichlet membrane,
clamped buckling and vibrating clamped plate eigenvalues, respectively.
We disprove Conjecture~1.5 of Buoso, Luzzini, Provenzano and Stubbe.
In every dimension $d\ge2$ and for every $p\ge1$ there is a smooth
bounded domain diffeomorphic to a ball on which
$\Lambda_j<\lambda_j\sigma_j$ for all $p<j\le2p$.
In particular, the first index is the only one at which the proposed
inequality holds on all such domains. For every pair of positive
indices $i,k$ we determine the least plate index dominating
$\lambda_i\sigma_k$ on all domains in each dimension $d\ge2$.
It is $i+k-1$. Two different arrangements of cuts in a rectangle
resolve the two orders of the planar indices. Even among smooth
strictly convex planar domains, reversals of the same-index
inequality occur at every prescribed $j\ge5$. On a fixed smooth domain the difference
$\Lambda_j-\lambda_j\sigma_j$ has a positive leading term of order
$j^{3/d}$, using three two-term Weyl laws.
The general smooth-domain conclusion uses preprints on buckling
asymptotics and periodic billiard trajectories.
\end{abstract}

\section{The order of the three spectra}
Let $\om$ be a bounded domain in $\R^d$, $d\ge2$. We use real functions
and write
\[
 M[u]=\norm{u}_2^2,\qquad G[u]=\norm{\nabla u}_2^2,\qquad
 E[u]=\norm{\Delta u}_2^2 .
\]
The min--max values of $G/M$ on $H^1_0(\om)$, and of $E/G$ and
$E/M$ on $H^2_0(\om)$, are denoted by $\la_j,\sg_j,\La_j$ in that
order. All three sequences start at $1$ and include multiplicities.
We use the closure of $C^\infty_c$ for the subscript zero, including
on the auxiliary open sets with cuts or corners.

For a single nonzero clamped displacement the identity
\begin{equation}\label{prod}
 \frac{E[u]}{M[u]}=\frac{G[u]}{M[u]}\frac{E[u]}{G[u]}
\end{equation}
gives Payne's first-eigenvalue comparison \cite{Payne}.
Buoso, Luzzini, Provenzano and Stubbe \cite[Conjecture 1.5]{BLPS}
asked whether on every smooth bounded domain
\begin{equation}\label{question}
                   \La_j>\la_j\sg_j\qquad(j\ge1).
\end{equation}
They proved this for intervals \cite[Proposition 4.1]{BLPS}.
In higher dimensions their Remark~2.13 gives the two products
$\la_1\sg_j$ and $\la_j\sg_1$ as lower bounds. The former also
follows from Buoso and Freitas \cite[Theorem 2.3]{BF} with $m=t=2$.
To recover
\eqref{question} from \eqref{prod} one would need to control the
order of the modes for both factors at once.

\begin{theorem}\label{main}
For each $d\ge2$ and positive integer $p$ there is a bounded $C^\infty$ domain
in $\R^d$, with closure diffeomorphic to the closed ball, on which
\begin{equation}\label{block}
    \La_{2p}<\la_{p+1}\sg_{p+1},\qquad
    \text{hence}\quad \La_j<\la_j\sg_j\quad(p<j\le2p).
\end{equation}
In the plane the ratio $\la_j\sg_j/\La_j$ can be made greater than
$1.01$ throughout this range. For each fixed $j\ge2$ all three
signs of $\La_j-\la_j\sg_j$ occur in this class.
\end{theorem}

There is a useful way to quantify the cost of the two separate
orderings. On the span of the first $i+k-1$ plate modes, impose
$M$-orthogonality to the first $i-1$ membrane modes and
$G$-orthogonality to the first $k-1$ buckling modes. A nonzero
displacement remains. Its membrane quotient is strictly greater
than $\la_i$. Indeed equality would give a Dirichlet eigenfunction
in $H^2_0$, whose zero extension solves the same Helmholtz equation
on $\R^d$, an impossibility by Fourier transformation. Thus
\begin{equation}\label{mixed}
                     \La_{i+k-1}>\la_i\sg_k .
\end{equation}
The non-strict inequality is also the usual singular-value product
bound applied to the embeddings from $H^2_0$ to $H^1_0$ and from
$H^1_0$ to $L^2$, with norms given by $E,G,M$ after taking square
roots. In particular $2p$ is the last index that can lie strictly below
$\la_{p+1}\sg_{p+1}$. Our examples reach this last index, with
a single pair of thresholds for the entire block.

\begin{theorem}\label{sharp}
For every $d\ge2$ and $i,k\ge1$ with $i+k\ge3$, a smooth bounded
domain with closure diffeomorphic to the closed ball can be chosen
so that $\La_{i+k-2}<\la_i\sg_k$. Thus $i+k-1$ is the least
universal plate index in \eqref{mixed}.
\end{theorem}

Joining components by thin tubes destroys convexity. We next
ask which reversals can already be seen on a single convex body.

\begin{theorem}\label{cvx}
For every integer $j\ge5$ there is a bounded smooth strictly
convex planar domain on which $\La_j<\la_j\sg_j$. Equality and
the opposite strict inequality also occur in this class at each
such index. For each $l\ge57$ a single domain gives the reversal
at all integers $6.94l\le j\le7.02l-3.53$. This interval contains
at least one integer and its length tends to infinity.
\end{theorem}

For a fixed domain the behavior changes at high frequency. Write
$a_n=\omega_n/(2\pi)^n$, where $\omega_n$ is the volume of the unit
$n$-ball, and put $m=d-1$. For $V=|\om|$ and $S=|\partial\om|$ set
\[
 x_j=\left(\frac{j}{a_d V}\right)^{1/d},\quad
 C=\frac{a_m S}{d a_d V},\quad
 b_d=\frac{\omega_{d-1}}{d\omega_d},\quad
 e_d=\frac{\Gamma((d+1)/4)}{4\sqrt\pi\,\Gamma((d+3)/4)} .
\]
\begin{theorem}\label{eventual}
On each fixed smooth bounded domain in $\R^d$, $d\ge2$,
\begin{equation}\label{asym}
       \La_j-\la_j\sg_j=2C(2e_d-b_d)x_j^3+o(x_j^3),
       \qquad 2e_d-b_d>0 .
\end{equation}
\end{theorem}

The threshold in Theorem~\ref{eventual} depends on the domain
even among smooth strictly convex planar domains.
Section~\ref{weyl} separates the use of the buckling preprint
\cite{WP} from that of the periodic-set theorem in \cite{PW}.
Theorems~\ref{main}--\ref{cvx} are independent of both inputs.

\subsection*{Related comparisons and outline}
The relation between the fundamental tones and the first buckling load
has a long history. See, for example, Ashbaugh and Laugesen \cite{AL}.
The shifted comparison $\la_{k+1}\le\sg_k$ involves two spectra.
For recent results and discussion see Buoso and Freitas \cite[\S4]{BF}
and Levitin and Polterovich \cite[Theorem 1]{LP}, who prove the
planar comparison for odd $k$. The counterexamples of Dai, Sun and
Zhang \cite{DSZb,DSZp} concern maximization of $\sg_2/\sg_1$ or
$\La_2/\La_1$ by a ball. Their use of internal supports is relevant
here, although the inequalities require different spectral data.
For a reversal at $j=2$ we seek two low plate modes while leaving
space for only one low mode of each of the other two problems.

In the plane two cuts along a symmetry line produce this effect.
The odd and even displacements satisfy different conditions along
the uncut part of the line. For unequal indices, the excess modes
can be supplied by thin rectangles in one direction. In the other
direction we need a larger second buckling load relative to the
plate frequency. Two additional short cuts allow us to use disks
for the excess modes. For convex domains we count modes in uncut
rectangles and bend two sides inward at three small indices. In
these cases the enclosing rectangle gives a starting count and a
complementary variational test removes the excess modes. In higher
dimensions we can assign the low membrane mode and the low buckling mode to
different components. A thin box and a cylinder work in dimensions
three and four. In higher dimensions small holes supply a positive
zeroth-order term in the plate energy. We then open the holes to
the exterior. All the constructions pass to smooth domains before
any high-frequency limit is taken.

\section{Counting and joining domains}\label{joining}
For thresholds $L,T,H$ with $H<LT$, consider the three counts
\[
   \#\{\la<L\},\qquad \#\{\sg<T\},\qquad \#\{\La\le H\}.
\]
All three counts add on disjoint unions of separated components. We will use the following bounds.
\begin{center}
\begin{tabular}{lccc}
\toprule
 & $\la<L$ & $\sg<T$ & $\La\le H$\\
\midrule
Planar domain $D$ or $D_*$ & $\le1$ & $\le1$ & $\ge2$\\
Component $A$ & $0$ & $\le1$ & $\ge1$\\
Component $B$ & $\le1$ & $0$ & $\ge1$\\
\bottomrule
\end{tabular}
\end{center}
In particular $p$ copies of $D$, or in higher dimensions $p$ copies of each of $A,B$,
give $\La_{2p}\le H<LT\le\la_{p+1}\sg_{p+1}$.
For the mixed indices in $d\ge3$ take $k-1$ copies of $A$ and $i-1$ copies
of $B$. There are at most $i-1$ low membrane and $k-1$ low buckling
modes, with at least $i+k-2$ low plate modes. In the plane
we combine the first row with just one other row, changing the
thresholds with the order of $i,k$.

\begin{lemma}\label{join}
Suppose the finitely many separated components are smooth bounded
domains with closures diffeomorphic to closed balls. Their three
direct sums are limits, at every fixed index, of the spectra of
smooth domains of the same topological type as one component.
\end{lemma}
\begin{proof}
Place the components in order in disjoint parallel slabs. Join
successive exposed points by disjoint arcs transverse at the ends,
otherwise exterior to all the components. Attach thin tubes along
the arcs and round the joins in shrinking neighborhoods. This
attaches each new ball by one collar between boundary disks.
The result is diffeomorphic to a closed ball after smoothing
corners. Indeed the feet can be chosen as small coordinate disks
in fixed ball parametrizations, and two half-balls joined along
flat disks by a product cylinder give the model for each attachment.
The domains eventually contain every compact subset of the open
union. Outside that union the additions lie in shrinking neighborhoods
of the boundaries and the arcs.

For the upper limit use compactly supported smooth approximations
to a finite-dimensional trial space. For the lower limit extend
the first $j$ mass-orthonormal eigenfunctions by zero to a fixed
box and pass to a common subsequence realizing the lower limit.
Energy bounds control $H^1$ for the membrane and $H^2$ for both
fourth-order problems, by Poincar\'e's inequality and
$\norm{D^2u}_2=\norm{\Delta u}_2$ after zero extension. Compactness
gives strong convergence in $L^2$ for the membrane and the plate,
and in $H^1$ for buckling. Thus the full mass Gram matrix is
preserved. The limits vanish almost everywhere outside the old
closures since the arcs have zero volume. Splitting by disjoint
cutoffs and using the zero traces on the smooth boundaries gives
membership in the respective $H^s_0$ spaces, $s=1,2$.
Weak lower semicontinuity on each linear combination and min--max
give the lower bound.
\end{proof}

We also use inner approximation. For increasing open sets exhausting
an open set, all three spectra converge at fixed indices by monotonicity
and compactly supported trials. For a bounded convex open set
containing the origin one can smooth the convex gauge by convolution,
add a small positive multiple of $|x|^2$ and take a regular sublevel
just below $1$. The resulting smooth strictly convex domains exhaust
from inside in the sense of eventual containment of compact sets.
Their closures are diffeomorphic to balls by radial parametrization
with a linear map near the origin.

\section{Planar rectangles with cuts}\label{planar}
Use coordinates $(x,y)\in(0,1)^2$ for the physical point
$(x,y/\sqrt t)$ with $t=3/5$. Remove the two segments
\[
   y=\tfrac12,\qquad 0<x\le\tfrac14\quad\text{or}\quad
                         \tfrac34\le x<1 .
\]
Call the resulting domain $D$. It is star-shaped about its centre.
The membrane on the full rectangle has second eigenvalue
$(1+4t)\pi^2$. We prove
\begin{equation}\label{plbounds}
 \la_2(D)\ge\tfrac{17}5\pi^2,\qquad
 \sg_2(D)\ge\tfrac{441}{50}\pi^2,\qquad
 \La_2(D)<2891 .
\end{equation}
The first bound follows by inclusion. The product of the two lower
bounds exceeds $1.01\cdot2891$. The shaded quarter $Q$ supports our plate construction. The right panel
shows the variant $D_*$ used in Section~\ref{pad}.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(433,130)%
\small%
\put(22,70){\color{ink!8}\rule{50pt}{50pt}}%
\put(22,20){\framebox(100,100){}}%
{\color{black!50}\multiput(72,20)(0,4){25}{\line(0,1){2}}}%
{\color{black!50}\multiput(47,70)(4,0){13}{\line(1,0){2}}}%
\put(22,69){\color{ink}\rule{25pt}{2pt}}%
\put(97,69){\color{ink}\rule{25pt}{2pt}}%
\put(47,70){\color{ink}\circle*{4}}%
\put(97,70){\color{ink}\circle*{4}}%
\put(47,55){\makebox(0,0){$1/4$}}%
\put(97,55){\makebox(0,0){$3/4$}}%
\put(47,96){\makebox(0,0){$Q$}}%
\put(10,70){\makebox(0,0){$\frac12$}}%
\put(72,6){\makebox(0,0){Slits in $(x,y)$ coordinates}}%
\put(150,70){\makebox(0,0){$\longrightarrow$}}%
\put(176,20){\color{ink!8}\rule{100pt}{100pt}}%
\put(176,20){\framebox(100,100){}}%
{\color{black!68}%
\linethickness{0.35pt}%
\put(201,20){\line(0,1){100}}%
\put(219.75,20){\line(0,1){100}}%
\put(224.4375,20){\line(0,1){100}}%
\put(226,20){\line(0,1){100}}%
\put(227.5625,20){\line(0,1){100}}%
\put(232.25,20){\line(0,1){100}}%
\put(251,20){\line(0,1){100}}%
\put(176,21.5625){\line(1,0){100}}%
\put(176,26.25){\line(1,0){100}}%
\put(176,45){\line(1,0){100}}%
\put(176,70){\line(1,0){100}}%
\put(176,95){\line(1,0){100}}}%
\put(176,19){\color{ink}\rule{50pt}{2pt}}%
\put(226,20){\color{ink}\circle*{4}}%
\put(226,6){\makebox(0,0){Hermite mesh on $Q$}}%
\put(324,20){\framebox(100,100){}}%
{\color{ink}\linethickness{1.7pt}%
\put(324,70){\line(1,0){31}}%
\put(393,70){\line(1,0){31}}%
\put(374,20){\line(0,1){4}}%
\put(374,116){\line(0,1){4}}%
\put(355,70){\circle*{3.5}}%
\put(393,70){\circle*{3.5}}%
\put(374,24){\circle*{3.5}}%
\put(374,116){\circle*{3.5}}}%
\put(374,6){\makebox(0,0){Four cuts in $D_*$}}%
\end{picture}
\end{center}

\subsection{How the cuts constrain the buckling modes}
The second bound uses only point values on the cuts. Extend a
clamped function to the rectangle by density and take its double sine
coefficients $u_{mn}$ in an orthonormal basis. Set
\[
  \mu=m^2+tn^2,\quad \tau=441/50,\quad w_{mn}=\mu(\mu-\tau).
\]
The form $(E-\tau\pi^2G)/\pi^4$ is
$\sum w_{mn}u_{mn}^2$. The sine functions diagonalize the
Dirichlet Laplacian. Clamping imposes additional constraints on
their coefficients. Within each parity class in $m,n$ for each
fixed $r$ of the relevant parity we have
\[
 R_r(u)=\sum_n n u_{rn}=0,\qquad S_r(u)=\sum_m m u_{mr}=0 .
\]
Indeed the two opposite normal derivatives separate the even and
odd indices. First apply this to interior smooth functions and
then use Cauchy--Schwarz and $\sum\mu^2u_{mn}^2<\infty$.
Reflections in both midlines preserve $H^2_0(D)$, so each parity
projection also vanishes on the cuts. When $n$ is odd this gives
\[
 P_z(u)=\sum_{m,n}(-1)^{(n-1)/2}
             \frac{\sin(m\pi z)}{\sin(a\pi z)}\,u_{mn}=0,
 \qquad 0<z\le1/4 ,
\]
where $a=1$ for odd $m$ and $a=2$ for even $m$. The series is
absolutely convergent since $\sum\mu^{-2}<\infty$.

There are just five negative weights, at
$(1,1),(1,2),(1,3),(2,1),(2,2)$, and no zero weights.
Impose the single extra condition $u_{12}=0$.
To count the remaining negative directions we use the idea of
intermediate problems for plates and membranes \cite{AW}. We give
the short index argument since the direction of the bound matters. If $c_{mn}$ is the column of coefficients
at position $(m,n)$ of a list of vanishing linear functionals,
form the symmetric matrix
\begin{equation}\label{gram}
            K=\sum_{m,n}\frac{c_{mn}c_{mn}^{\,t}}{w_{mn}}
\end{equation}
within the parity class. For a symmetric form $Q$ write $n_-(Q)$
for its negative index. The negative index on the constrained
space is at most
\begin{equation}\label{cost}
        \#\{(m,n):w_{mn}<0\}-n_-(K).
\end{equation}
Indeed, for a vector $b$ take the sequence
$(c_{mn}^{\,t} b/w_{mn})_{mn}$. It has finite weighted energy
$\sum\mu^2|u_{mn}|^2$ by the same summability estimates as for the
functionals. The diagonal form on these sequences pulls back to $K$
and they are form-orthogonal to the constrained space. The negative
subspaces therefore add. In particular we may replace $K$ in
\eqref{cost} by any upper bound in the order of quadratic forms.

Let $\zeta=(2\pi)^{-1}\arccos(1/5)$. The table gives the full
calculation. In each row the constraints are ordered as written.
The last column lists the positions of the negative pivots of the
upper bound $K^+$ defined below, counting from one.
\begin{center}
\begin{tabular}{@{}llcc@{}}
\toprule
Negative positions & Constraints & Size & Negative pivots\\
\midrule
$(1,1),(1,3)$ & $R_1,R_3,S_1,S_3,P_{1/4},P_\zeta$ & 6 & $1,6$\\
$(2,1)$ & $R_2,S_1,P_{1/4}$ & 3 & $3$\\
$(2,2)$ & $R_2,S_2$ & 2 & $2$\\
\bottomrule
\end{tabular}
\end{center}
Here is a reproducible rule for the entries. Keep $m,n\le N=256$
in \eqref{gram}. At $1/4$ use the signs of $\sin(m\pi/4)$,
including zeros. At $\zeta$ the sine ratios for $m=1,3,\ldots$
start with $1,7/5$ and obey $h_{m+2}=(2/5)h_m-h_{m-2}$.
Round each entry of each summand down to a multiple of $10^{-10}$.
For matrix size $r$ add $r\,128^2\,10^{-10}$ to each diagonal
entry. This bounds the operator norm of the accumulated rounding
error by the maximum absolute row sum. Finally add $3/(N-1)$
on each derivative diagonal and $15/N^2$ on each point diagonal
to obtain $K^+$. The exact pivot signs here can be checked by
recording sign changes of successive leading principal minors,
starting with the empty minor $1$. No leading minor vanishes.
We give the integer recurrence below.

To verify the tail bound, set $l=\max(m,n)>N$. Then
$w_{mn}\ge l^4/3$. At most one derivative constraint is active
at a position outside the square. Its squared contribution divided
by the weight sums to at most $3/(2(N-1))$ for a fixed parity,
by telescoping $1/(l^2-1)$. There are at most $l$ positions
with maximum $l$ in the class. Each point coefficient has square
at most $5/2$. Use $(a+b)^2\le2a^2+2b^2$ first between derivative
and point terms, then between the two point terms. Since
$\sum_{l>N}l^{-3}\le1/(2N^2)$ with all integers included,
the diagonal additions dominate the tail. By \eqref{cost} the
three rows have no remaining negative directions. The condition
$u_{12}=0$ cost at most one dimension, proving the middle
inequality of \eqref{plbounds}.

\subsection{Two low plate modes}
The estimates just used are lower bounds. For the plate we need
admissible displacements satisfying both clamped conditions along
each cut. We give two small determinant tests using bicubic Hermite
interpolation. Refining the mesh towards a slit tip allows the
normal derivative to change rapidly on the open part of the midline.

Use the upper left quarter in coordinates $x$ and $s=y-1/2$.
The coordinate knots are given by
\begin{align*}
 128X&=(0,16,28,31,32,33,36,48,64),\\
 128Y&=(0,1,4,16,32,48,64).
\end{align*}
Use $C^1$ piecewise cubics on each axis, with nodal value and
derivative numbered $2r,2r+1$ at knot $r$, starting with knot zero.
For either knot vector write $M_X,G_X,E_X$ or $M_Y,G_Y,E_Y$
for the Gram matrices of derivative orders $0,1,2$, respectively.
On an interval of length $h$, in the unit coordinate $z$, the four
functions are
\[
  1-3z^2+2z^3,\quad h(z-2z^2+z^3),\quad
  3z^2-2z^3,\quad h(z^3-z^2).
\]
For order $a$ integrate the products of their $a$th derivatives
in $z$ and multiply by $h^{1-2a}$.

Reflect evenly in $x$ and with parity $\delta=0$ (even) or $1$
(odd) in $s$. Retain just the tensor coordinates
\begin{equation}\label{coords}
 2\le i\le16,\qquad 0\le j\le11,\qquad j\ne1-\delta,\qquad
                   (j\ge2\ \text{or}\ i\ge10).
\end{equation}
The outer edges are clamped and the last condition kills both
traces along the slit, through the knot $x=1/4$. The reflected
functions are $C^1$ with bounded piecewise second derivatives.
Their values and gradients are $O(r^2)$ and $O(r)$ at distance
$r$ from the boundary, including at the slit tips. Cutting off
in a boundary layer of width $\eta$ with derivatives of orders
one and two bounded by $O(\eta^{-1})$ and $O(\eta^{-2})$, then
mollifying, proves membership in $H^2_0(D)$. Such cutoffs follow
by mollifying the indicator of the set at distance $>2\eta$
from the boundary.

In lexicographic order on \eqref{coords} restrict the matrix
\begin{equation}\label{plateM}
 E_X\otimes M_Y+2tG_X\otimes G_Y+
 t^2 M_X\otimes E_Y-2891M_X\otimes M_Y .
\end{equation}
This represents $E-2891M$ up to a positive common factor, by
integration by parts. In each parity the first 156 leading
principal minors are positive and the last, of order 157, is
negative. For reproducibility the complete determinant calculation
is specified by the following recurrence. Clear the denominators
of \eqref{plateM} after restriction, divide by the positive gcd
of all entries, and start with $p=1$. At each step record the
first diagonal entry $q$ of the current matrix $A$ and replace
\[
       A\ \longleftarrow\
       \left((q A_{ij}-A_{i1}A_{1j})/p\right)_{i,j>1},
       \qquad p\ \longleftarrow\ q .
\]
The recorded integers are the successive leading minors by the
bordered determinant identity. As checks, the final integers
modulo $1\,000\,000\,007$ are $17\,502\,231$ and $997\,072\,147$
in even and odd order. The signs use the full integers.
Each space therefore has a negative direction. The directions are
orthogonal for both forms by symmetry, proving \eqref{plbounds}.

A Riemann map of the disk onto $D$, restricted to smaller concentric
disks, gives smooth inner approximations with closures
diffeomorphic to disks. This gives the first row of the count table for $D$.

\subsection{Unequal indices in the plane}\label{pad}
Until the end of Section~\ref{convex} we quote triples $(L,T,H)$
in units of $\pi^2,\pi^2,\pi^4$, respectively. Once $\min(i,k)-1$
copies of a two-mode domain have been used, only one kind of
component is missing. The following choices yield at least
$2(\min(i,k)-1)+|i-k|=i+k-2$ plate modes, while allowing at most
$i-1$ membrane and $k-1$ buckling modes below their thresholds.
\[
\begin{array}{c|cc|ccc}
 &\min(i,k)-1\text{ copies}&|i-k|\text{ copies}&L&T&H\\\hline
 i>k&D&\text{rectangle }B&3.4&8.82&2891/\pi^4\\
 k>i&D_*&\text{disk }A&5.4&16.89&91.2
\end{array}
\]
For instance, for $(i,k)=(2,3)$ one copy of $D_*$ and one
disk allow at most one membrane mode and two buckling modes
below the thresholds, but supply three plate modes.
Using a different pair of thresholds in each row is important.
For example, on scaling the disk to a prescribed first membrane
value, the first plate value grows as its square. Thus the
quantity to make large on the two-mode domain paired with the
disk is the ratio of the second buckling load to the square
root of the second plate value.

\paragraph{The two extra components.}
For $i>k$ use a rectangle of sides
$1,1/\sqrt{z}$, $z=0.12$, shrunk by a factor $1/\sqrt{2.3}$.
Before shrinking its second membrane value is $1+4z$, and its first
buckling value is at least $3.84$ by the rectangle test of
Section~\ref{recttest} below (all four upper counts are zero).
The first plate value is below $5.57$ by using
$f_{1/2}, f_{-3/2}$ of Section~\ref{boxes} on the two axes.
Multiplication by $2.3,2.3,2.3^2$ gives the required row $B$
of the count table.

For $k>i$ we have $LT=91.206>91.2$. Put $q=2.4048$. On the unit disk $j_{0,1}>q$ and $j_{2,1}>5$.
Indeed $J_0(q)>0$ by the series test below and $J_0'=-J_1<0$
up to $q$. For order two the same series test at $5$ applies
since $5<2+\pi$ (see Section~\ref{boxes}).
Take radius $q/(\pi\sqrt L)$. The ball formulas \eqref{abc}
give $\la_1/\pi^2>L$ and $\sg_2/\pi^2>25L/q^2>T$.
The trial $(1-r^2)^2(1-r^2/4)$ on the unit disk has quotient
$10752/103$, so the scaled plate value in our units is at most
$(10752/103)L^2/q^4<H$.

\paragraph{A second two-mode domain.}
The disk requires a high buckling threshold relative to the plate
threshold. We add two short cuts at the midpoints of the other sides.
In the same coordinates as for $D$, use $t=11/10$ and remove
\[
 \{y=1/2,\ \min(x,1-x)\le .31\}\ \cup\
 \{x=1/2,\ \min(y,1-y)\le .04\}.
\]
Call the result $D_*$. It is still star-shaped about the centre.
Our task is to show that
\begin{equation}\label{secondtriple}
 \la_2(D_*)\ge5.4\pi^2,\qquad
 \sg_2(D_*)\ge16.89\pi^2,\qquad \La_2(D_*)<91.2\pi^4 .
\end{equation}

For the membrane only $(1,1)$ and $(2,1)$ have negative
$\mu-L$, where $\mu=m^2+tn^2$. In the class of even $m$ and odd $n$,
integrate the trace on the horizontal slit against $\sin(2\pi x)$
on $(0,1/4)$. The constraint coefficients are
$(-1)^{(n-1)/2}d_m$, where
\[
 d_m=\int_0^{1/4}\sin(m\pi x)\sin(2\pi x)\,\dd x,\qquad
 d_2=1/8,\qquad \sum_{m\ge1} d_m^2=1/16 .
\]
The last sum is over all positive $m$ by Parseval, so the even
subsum is at most $1/16$. For $n\ge3$ one has $\mu-L\ge n^2-1$ in this class, and for
$n=1,m\ge4$ one has $\mu-L>10$. Hence the positive part of
the constraint sum \eqref{gram} with weights $\mu-L$ is at most
$(1/4+1/10)/16<d_2^2/(L-4-t)$. Here
$\sum_{n\ge3,\ n\ \mathrm{odd}}1/(n^2-1)=1/4$.
This also proves continuity of the constraint in the membrane norm.
Weighted Cauchy--Schwarz removes the negative direction $(2,1)$.
The equality $\mu=L$ at $(1,2)$ presents no difficulty.

\paragraph{Buckling on the four-cut domain.}
Use $w=\mu(\mu-T)$. In each parity $(a,b)$ starting at $m=a,n=b$
use $R_a,\ldots,R_{a+6},S_b,\ldots,S_{b+6}$ in steps of two,
followed by the constraints in the table. Here $P_x,Q_y$ are point
values at $(x,1/2),(1/2,y)$ with coefficients
$\sin(m\pi x)\sin(n\pi/2)$ and $\sin(m\pi/2)\sin(n\pi y)$.
For $I$ integrate the $y$ derivative on the horizontal slit
from $.17$ to $.31$, giving coefficients
\[
     (-1)^{n/2} n\,\frac{\cos(.17m\pi)-\cos(.31m\pi)}m .
\]
All constraints vanish by approximation from the cut domain.
The lists $X_*,Y_*$ in thousandths are
\[
  (310,305,292,272,244,209,167,118,62),\qquad
  (40,38,33,25,14).
\]
\begin{center}
\begin{tabular}{@{}cccc@{}}
\toprule
$(a,b)$ & Negative weights & Additional constraints & Negative pivots\\
\midrule
$(1,1)$ &3& $P_{X_*},Q_{Y_*}$ & $1,9,20$\\
$(1,2)$ &2& none & $5$\\
$(2,1)$ &2& $P_{.31}$ & $1,9$\\
$(2,2)$ &1& $I$ & $9$\\
\bottomrule
\end{tabular}
\end{center}
Subtracting the pivot counts from the weight counts gives $0,1,0,0$.
To construct the upper matrix, truncate at $N=2000$
in both indices. Add $1.02/N$ to each edge derivative diagonal,
$8/N^2$ to each point diagonal, and $3/N$ to the $I$ diagonal if present.
Indeed outside the square $w\ge c(m^2+n^2)^2$ with $c=1-T/N^2$.
Separate edge and additional constraints with a factor two as before.
The edge cost is at most $1/(c(N-1))$. For points in the odd--odd class the sum of
$1/(m^2+n^2)^2$ is at most $1/(4(N-1)^2)$, since the maximum
index $l$ has fixed parity, with at most $l$ positions, and we
can integrate $s^{-3}$ over $[l-2,l]$ for each term. In the
mixed parity case sum over the two possible parities of $l$,
with only one point instead of fourteen.
For $I$, first take $n>N$ and use
$\sum_{m\ \mathrm{even}}4/m^2<2$.
For $m>N$ use
$\sum_{n\ \mathrm{even}}(m^2+n^2)^{-1}\le\pi/(4m)$ by integration.
The resulting bound is $2((N-1)^{-1}+2/N^2)/c<3/N$.

In the finite sum round $1/w$ down in units of $10^{-32}$.
Use a sine table at multiples of $\pi/1000$ with error below
$2\cdot10^{-28}$, including cosines by translation. On the first quadrant use the degree 41 sine series. To form the
argument for $h\pi/1000$, round $\pi$ down in units of $10^{-36}$
by Machin's formula, multiply by $h/1000$ and round down again.
Use the same units to round down successive
term magnitudes, then round the sum down in
units of $10^{-28}$. The ratio of successive term magnitudes is
at most $4/6$, so the accumulated error before final rounding
is at most $100\cdot10^{-36}+2^{43}/43!$. Round the cosine difference divided by $m$ down in
units of $10^{-28}$ as well. For the resulting coefficient error
$\eta=4N\cdot10^{-28}$ is an upper bound. Since $|1/w|\le100$
in the square, the entrywise error per summand is bounded by
$100\eta(2N+\eta)+N^2\,10^{-32}$. Multiplying by $10^6$ and by the
maximum matrix size $22$ gives less than $10^{-11}$. Add this
last quantity to all diagonals before the pivot test.

\paragraph{Plate on the four-cut domain.}
Use the same Hermite construction as in \eqref{coords}, with
refinement at both tips. Write $a=.31$, $b=.46$, $c=.5$ and
$P=\{2^{-r}:0\le r\le5\}$. List the distinct elements of each set
in increasing order.
\[
 \begin{split}
 X&=\bigcup_{p\in P}\{a(1-p),a+(c-a)p,c-(c-a)p\},\\
 Y&=\{0,b\}\cup\bigcup_{p\in P}\{bp/2,b-bp/2,b+(c-b)p\}.
 \end{split}
\]
If the two full interval matrices have orders $s_X,s_Y$, keep
$2\le i\le s_X-2$, $0\le j\le s_Y-3$, $j\ne1-\delta$ and impose
\[
 (j\ge2\ \text{or}\ X_{\lfloor i/2\rfloor}>a),\qquad
 (i<s_X-2\ \text{or}\ Y_{\lfloor j/2\rfloor}<b).
\]
The knots $a\in X$ and $b\in Y$ are essential. Each span along a
cut has both endpoints on that cut, including the span starting
at $b$ on the vertical cut. At both endpoints the value, the normal
derivative and their tangential derivatives vanish by the restrictions
above. Thus both cubic traces vanish identically on every such span.
In \eqref{plateM} replace
$2891$ by $91.2(3.14159)^4$ and use the new $t$. Both matrices
$A$ have order 1061. The following integer recipe gives a
one-dimensional negative restriction in each case.

Set $D_0=10^{32}$, truncate $D_0 A$ toward zero entry by entry,
and eliminate in lexicographic order. With pivot $p$ and remaining
pivot row $v$ subtract $\lfloor v_i v_j/p\rfloor$ from each
trailing entry. Keep the pivot rows. Set the last coordinate of
$z$ to $D_0$ and, in reverse order, set each earlier coordinate to
$\lfloor-v^t z_{\rm tail}/p\rfloor$. Direct substitution in the
original rational matrix gives
$z^tAz/D_0^2<-0.097$ and $<-0.254$, respectively. Only these
two quadratic-form values are used. As a check, reconstructing
the bicubic on each of the $16\cdot18$ cells and integrating
$(u_{xx}+t u_{ss})^2$ directly gives the same energy.
Reflection gives the two orthogonal
directions, and we pass to smooth inner approximations as for $D$.

\section{Strictly convex planar examples}\label{convex}
We use rectangles for $j=7$ and $j\ge9$. At three other indices
a change in the width of the rectangle near its ends separates
modes that are too close for our rectangle tests. We first give
the finite rectangle estimates, which also supply the starting
counts for domains with curved sides. The last step treats all
large indices at once.

\subsection{A finite rectangle test}\label{recttest}
Write $R_l=(0,1)\times(0,l)$ and $t=l^{-2}$. As before all
counts include multiplicity, and thresholds use the units
$\pi^2,\pi^2,\pi^4$. For buckling use \eqref{gram}--\eqref{cost}
at threshold $T$, with weights $(m^2+tn^2)(m^2+tn^2-T)$.
In parity $(a,b)$ use the first six $R$ constraints and the first
$\lceil 3l\rceil$ $S$ constraints, starting at $a,b$, respectively.
Truncate at $m\le U=64$, $n\le W=2\lceil32l\rceil$. Add to
the $R$ and $S$ diagonals, respectively,
\[
      \frac{1}{2(W-1)t(t-T/W^2)},\qquad
      \frac{1}{2(U-1)(1-T/U^2)} .
\]
Only one constraint at a time occurs outside this rectangle of
indices. These bounds follow by summing $1/(r^2-1)$ over one
parity as in Section~\ref{planar}. In every use of this test
$T<\min(U^2,tW^2)$ and there are no zero weights.

For the plate let $P_n$ denote the Legendre polynomial normalized
by $P_n(1)=1$. Put
\[
 F_n(u)=\int_{-1}^{2u-1}(2u-1-z)P_n(z)\,\dd z,\quad 0\le u\le1 .
\]
For $n\ge2$ these are clamped by orthogonality to $1,z$.
After scaling each axis to the unit interval, use the products
\[
 F_{a+1+2i}(x) F_{b+1+2q}(y),\qquad
 0\le i<6,\quad 0\le q<\lceil j/2\rceil+5,
\]
ordered by $q$ then $i$. Their degrees give independence.
Form \eqref{plateM} with $2891$ replaced by $H(3.14159)^4$,
where $H=LT$ and $L$ is the $j$th value of $m^2+tn^2$.
A negative direction at this smaller threshold gives a strict
upper bound. To compute the entries use
$\int_{-1}^z P_r=(P_{r+1}(z)-P_{r-1}(z))/(2r+1)$ for $r\ge1$.
Each factor thus couples only to itself and the two nearest
indices on each side.

\paragraph{Integer elimination for counts.}
Here and below the small matrices can be checked by leading minors.
For the rectangle test we give a faster one-sided variant. Scale
a symmetric matrix of size $s$ by $10^{38}$, round entries down
to integers and add $s$ on the diagonal. This produces an upper
matrix by the row sum bound. For the constraint matrix first
round the reciprocals of the weights down in units of $10^{-50}$.
The error of each scaled sum entry is below one since
$UW\max(U,W)^2<10^{12}$ in these tests. Round the scaled sums
and tail bounds down separately and add a further $2s$ on the
diagonal to cover both errors.

For a pivot $p\ne0$ with remaining row $v$, add
$\lfloor-v_i v_j/p\rfloor$ to the trailing entries. Add the
number of nonzero coordinates of $v$ on the corresponding
diagonals. This gives an upper bound on the exact Schur complement
by the same row sum argument. Count one if $p<0$ and proceed.
By congruence and induction the total is a lower bound on the
negative index, as required for both matrices. All divisions here
are integer operations with the indicated rounding. The test checks
each pivot for nonvanishing.

\paragraph{Parameters.}
The following rational inputs give a buckling upper count at most
$j-1$ and a plate lower count at least $j$, on summing the four
parities. For example, at $j=19$ the membrane value $136/15$
is attained at both $(3,1)$ and $(1,11)$. The two counts are
bounded by $18$ and $19$ in the respective directions.
\begin{center}
\small
\begin{tabular}{@{}rrr@{\qquad}rrr@{\qquad}rrr@{}}
\toprule
$j$&$t$&$T$&$j$&$t$&$T$&$j$&$t$&$T$\\
\midrule
7&0.184&8.59 & 19&1/15&11.3659 & 30&0.14562&23.9341\\
9&0.14397&8.9778 & 20&0.10317&15.3652 & 31&0.04769&15.6996\\
10&0.37781&15.609 & 21&0.3&24.7782 & 32&0.14919&24.7007\\
11&0.11773&9.4096 & 22&0.04451&10.6466 & 33&0.16299&25.6584\\
12&0.24836&15.7012 & 23&0.08725&15.5079 & 34&0.12513&24.144\\
13&0.09934&9.875 & 24&0.21373&23.9729 & 35&0.27212&35.8672\\
14&0.2102&15.7564 & 25&0.0698&15.5456 & 36&0.28658&36.5493\\
15&0.18859&15.7865 & 26&0.07493&15.7315 & 37&0.10453&24.1741\\
16&0.46351&24.3609 & 27&0.171&24.0098 & 38&0.15672&28.1417\\
17&0.07533&10.8646 & 28&0.17923&24.0981 & 39&0.22547&35.7269\\
18&0.05519&9.9534 & 29&0.10002&18.5924 & 40&0.23474&36.4326\\
\bottomrule
\end{tabular}
\end{center}
For $41\le j\le210$ the same test works with
$T=15.75$ and $l=(j+\delta)/6.93$. Take $\delta=1$ except at the
indices in the following table.
\[
 \begin{array}{c|cccc}
 \delta &-1/2&0&5/4&3/2\\\hline
 j&42&44,46,54,60,62,75&51,65,78&45,67
 \end{array}
\]
For instance at $j=210$ the upper count is $209$ and the lower
count is $212$. This finite calculation is performed separately
at each integer. No interpolation in $l$ is used.

\subsection{Curved sides at indices five, six and eight}\label{curved}
Use the physical coordinates $(r/2,s/(2\sqrt t))$ and take
\[
             |r|<1,\qquad |s|<h(r)=1-\eta r^{2d_0}.
\]
These domains are convex since $h$ is concave. The parameters and
the bounds to be proved are
\begin{equation}\label{ovaldata}
\begin{array}{c|ccc|rrr}
 j &d_0&\eta&t&\la_j/\pi^2\ge L&\sg_j/\pi^2\ge T&\La_j/\pi^4<H\\\hline
 5&1&.25&.2365&5.12&8.31&42.5\\
 6&1&.30&6.14&32.6&52.3&1702\\
 8&2&.50&.1216&5.67&8.60&48.74
\end{array}
\end{equation}
In all three rows $H<LT$. The outlines below show each domain
inside its enclosing rectangle, preserving its aspect ratio.
\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(330,100)%
\small%
{\color{black!32}\linethickness{0.4pt}%
\put(31.791,18.5){\framebox(38.419,79){}}}%
{\color{ink}\linethickness{0.85pt}%
\put(31.791,28.375){\line(0,1){59.25}}%
\put(70.209,28.375){\line(0,1){59.25}}%
\qbezier(31.791,87.625)(51,107.375)(70.209,87.625)%
\qbezier(31.791,28.375)(51,8.625)(70.209,28.375)%
}%
\put(51,5){\makebox(0,0){$j=5$}}%
{\color{black!32}\linethickness{0.4pt}%
\put(111,36.207){\framebox(108,43.585){}}}%
{\color{ink}\linethickness{0.85pt}%
\put(111,42.745){\line(0,1){30.51}}%
\put(219,42.745){\line(0,1){30.51}}%
\qbezier(111,73.255)(165,86.33)(219,73.255)%
\qbezier(111,42.745)(165,29.67)(219,42.745)%
}%
\put(165,5){\makebox(0,0){$j=6$}}%
{\color{black!32}\linethickness{0.4pt}%
\put(265.226,18.5){\framebox(27.548,79){}}}%
{\color{ink}\linethickness{0.85pt}%
\put(265.226,38.25){\line(0,1){39.5}}%
\put(292.774,38.25){\line(0,1){39.5}}%
\qbezier(265.226,77.75)(266.603,85.504)(267.981,89.41)%
\qbezier(267.981,89.41)(269.358,93.341)(270.736,94.94)%
\qbezier(270.736,94.94)(272.113,96.564)(273.49,96.994)%
\qbezier(273.49,96.994)(274.868,97.449)(276.245,97.468)%
\qbezier(276.245,97.468)(277.623,97.512)(279,97.5)%
\qbezier(279,97.5)(280.377,97.512)(281.755,97.468)%
\qbezier(281.755,97.468)(283.132,97.449)(284.51,96.994)%
\qbezier(284.51,96.994)(285.887,96.564)(287.264,94.94)%
\qbezier(287.264,94.94)(288.642,93.341)(290.019,89.41)%
\qbezier(290.019,89.41)(291.397,85.504)(292.774,77.75)%
\qbezier(265.226,38.25)(266.603,30.496)(267.981,26.59)%
\qbezier(267.981,26.59)(269.358,22.659)(270.736,21.06)%
\qbezier(270.736,21.06)(272.113,19.436)(273.49,19.006)%
\qbezier(273.49,19.006)(274.868,18.551)(276.245,18.532)%
\qbezier(276.245,18.532)(277.623,18.488)(279,18.5)%
\qbezier(279,18.5)(280.377,18.488)(281.755,18.532)%
\qbezier(281.755,18.532)(283.132,18.551)(284.51,19.006)%
\qbezier(284.51,19.006)(285.887,19.436)(287.264,21.06)%
\qbezier(287.264,21.06)(288.642,22.659)(290.019,26.59)%
\qbezier(290.019,26.59)(291.397,30.496)(292.774,38.25)%
}%
\put(279,5){\makebox(0,0){$j=8$}}%
\end{picture}
\end{center}

We explain the lower bounds first.
Consider $j=5$. The enclosing rectangle allows six membrane
eigenvalues below $5.12$, two too many. In two different symmetry
classes we will locate one eigenvalue above $5.12$ but still below
the next possible rectangle mode. This reduces the upper count from six to four. This only requires finding an eigenvalue in an open
interval, without identifying its position in the spectrum.

\paragraph{An interval test.}
Write $A,B$ for the energy and mass of either problem, without
normalization, and let $K$ satisfy $A(Ku,v)=B(u,v)$. Its eigenvalues
are the reciprocals of the original ones. Work throughout in a
fixed reflection class. If $0<U<R$ and
\begin{equation}\label{interval}
 A[u]-\pi^2(U+R)B[u]+\pi^4 UR\,C<0,\qquad C\ge A[Ku],
\end{equation}
there is an eigenvalue in $(\pi^2 U,\pi^2 R)$. Indeed in an
$A$-orthonormal eigenbasis the form with $C=A[Ku]$ has diagonal
entries $(1-\pi^2 U/\lambda)(1-\pi^2 R/\lambda)$ for the eigenvalues
$\lambda$ of the problem in question. This is the elementary
spectral argument behind complementary eigenvalue bounds. For
flux reconstructions in the Lehmann--Goerisch method see
Vejchodsk\'y \cite{Vej}.

For the membrane take $C=\|F\|_2^2$ for any field with
$-\operatorname{div} F=u$. Integration by parts gives
$G(Ku,v)=\ip{F}{\nabla v}$, whence $G[Ku]\le C$.
For buckling take $C=\|u+w\|_2^2$ with $w$ harmonic. Indeed
$E(Ku,v)=G(u,v)=\ip{u+w}{-\Delta v}$ by density in $H^2_0$.
The freedom to add $w$ is useful since the range of $-\Delta$
on clamped functions is orthogonal to every harmonic polynomial.

Number the parities of $r,s$ in the order even--even, even--odd,
odd--even, odd--odd by $p=0,1,2,3$. To obtain the rectangle
upper counts at $L,T$ in the next table, sort the membrane
values and apply Section~\ref{recttest} with
$(a,b)=(1+\lfloor p/2\rfloor,1+(p\bmod 2))$.
\[
\begin{array}{c|cc|cc}
 &\text{membrane}&\text{buckling}&
 \multicolumn{2}{c}{\text{intervals specified by }(p,R)}\\
 j&&&U=L&U=T\\\hline
 5&(2,2,1,1)&(2,2,0,0)&(1,9),(3,7)&---\\
 6&(3,1,2,1)&(3,1,2,0)&(0,55),(3,40)&(1,56)\\
 8&(3,3,2,1)&(3,3,1,1)&(1,8),(2,7)&(3,9.4)
\end{array}
\]
For each listed interval the same rectangle bound in that
parity holds at its upper endpoint $R$ by the same tests.
Zero extension preserves the class. Consequently \eqref{interval}
subtracts one for each indicated pair, leaving at most $j-1$
in both counts on the curved domain.

\paragraph{Polynomial spaces and signs.}
Here are the complete details of the interval and plate tests.
Set $(a,b)=(\lfloor p/2\rfloor,p\bmod 2)$, $v=s/h(r)$, and take
\begin{equation}\label{curvetrial}
   u=h^2 X(r)Y(v),\quad
   X(r)=(1-r^2)^k r^{a+2i},\quad
   Y(v)=(1-v^2)^k v^{b+2q},\qquad 0\le i,q<n ,
\end{equation}
in lexicographic order. Use $k=1$ for the membrane and $k=2$
for both clamped problems. The factors enforce the required
traces, including the gradient in the latter case. Since $h$ is
bounded away from zero the functions are smooth up to the edges
and the cutoff argument of Section~\ref{planar} applies.

For each membrane column define
\[
  2F=\left(0,-h^3 X(r)\int_0^v Y(y)\,\dd y\big/\sqrt t\right).
\]
Append columns with $u=0$ and
$2F=(z_s,-z_r/\sqrt t)$ where
$z=h(r)r^i v^q$, $(i,q)\ne(0,0)$,
$0\le i,q\le 2n+1$, $i\equiv1-a$, $q\equiv1-b$ modulo two,
in lexicographic order. Here the subscripts are derivatives
in $(r,s)$, so these fields are divergence free in the physical
coordinates. For buckling append $m$ pure harmonic columns, using
the real part if $b=0$ and $\sqrt t$ times the imaginary part if
$b=1$ of
\[
           (r+\mathrm i s/\sqrt t)^{a+b+2l},\quad 0\le l<m .
\]
All coefficients in the integrated forms are rational after
replacing $\pi$ by the appropriate endpoints of its enclosure.

For clarity, to form the matrices in $(r,v)$ use the measure
$h(r)\,\dd r\,\dd v/4$ on $(-1,1)^2$, dropping a common factor.
The physical derivatives are $2(\partial_r-(h'/h)v\partial_v)$
and $(2\sqrt t/h)\partial_v$. In particular, with $f=h^2 X$,
\[
 \tfrac14\Delta u=f''Y-
 \big(2hh'X'+(2(h')^2+hh'')X\big)vY'
 +X\big((h')^2v^2+t\big)Y'' .
\]
Use $G[u]=\ip{u}{-\Delta u}$. The one-variable average of a
power of degree $l$ is zero for odd $l$ and $1/(l+1)$ otherwise.
For \eqref{interval} use $3.14159$ in the negative term and
$3.14160$ in the positive term involving $\pi$. For the plate
use $E-H(3.14159)^4 M$.

The table gives the negative pivot positions by the exact minor
recurrence of Section~\ref{planar}. For the interval tests the
entries are $(n,\text{pivot})$ and $(n,m,\text{pivot})$ in the
order of the intervals above. For the plate the four lists are
in parity order with the common $n$ shown.
\[
\begin{array}{c|cc|c|cccc}
 j&\text{membrane}&\text{buckling}&n&\multicolumn{4}{c}{\text{plate}}\\\hline
 5&(4,28),(3,23)&---&5&1,2&1,14&11&---\\
 6&(5,51),(4,33)&(4,8,20)&6&1,7,25&13&1,7&---\\
 8&(6,67),(6,69)&(7,9,58)&7&1,2,4&1,2,38&1&41
\end{array}
\]
In particular every interval test is negative on a line and
the plate has at least $j$ negative directions. This proves
\eqref{ovaldata}.

\subsection{Long rectangles}
For all $l>0$ we shall prove
\begin{align}
 \#\{\la<10.6\pi^2\}&<6.94l,\nonumber\\
 \#\{\sg<15.7\pi^2\}&<6.94l,\label{stripcounts}\\
 \#\{\La<166\pi^4\}&>7.02l-4.53.\nonumber
\end{align}
The membrane bound follows by summing
$l\sqrt{10.6-m^2}$ over $m=1,2,3$.
A related mixed-boundary separation is used by Buoso and Parini
\cite[\S5]{BP} to study thin annuli. For the other two counts
expand in sines along the long direction
and put $x=n/l$, $y=x^2$. For a transverse displacement $v$ on
$(0,1)$ define
\[
 M_0=\norm v^2,\quad G_0=\norm{v'}^2/\pi^2,\quad
 E_0=\norm{v''}^2/\pi^4,\qquad
 E_y=E_0+2yG_0+y^2 M_0 .
\]
On each sine the two mass forms are $G_0+yM_0$ and $M_0$ in
these units. To bound the buckling count above we may drop
clamping at the ends of the long direction. For the plate we
use a clamped beam comparison in that direction.

\paragraph{Buckling.}
Let $w_m(y)=(m^2+y)(m^2+y-15.7)$. There are at most two
negative odd weights, with indices $1,3$, and at most one
negative even weight, with index $2$. The constraint in each
parity has coefficients $m$. We show that the odd part has
negative index at most one, dropping to zero for $x\ge3.78$,
and that the even part has index zero for $x\ge3.15$.

Here are elementary one-variable bounds for this step. Put
\[
 B_k(y)=\sum_{\substack{k\le m\le20\\m-k\ {\rm even}}}
       \frac{m^2}{w_m(y)}+\frac1{40(1-15.7/441)} .
\]
When all the weights in this tail are positive, $B_k$ bounds
the sum from $k$ to infinity, by telescoping from $21$ or $22$.
For $0\le y<6.7$ the two odd weights are negative and
\[
 \frac1{-w_1(y)}+\frac9{-w_3(y)}>B_5(y).
\]
For an explicit rational check, for $s=i/20$, $0\le i\le133$,
the minimum of
\[
      \frac1{-w_1(s+1/20)}+\frac9{-w_3(s)}-B_5(s)
\]
lies between $0.00083$ and $0.00084$ by substitution. These
are lower bounds on the corresponding intervals since
$1+y<15.7/2<9+y$. Thus \eqref{gram} is negative on this one
constraint, removing one negative direction. For $y\ge6.7$
there is already at most one negative odd weight.
At $(m,x)=(1,3.78),(2,3.15)$ direct substitution gives
\[
             \frac{m^2}{-w_m(x^2)}-B_{m+2}(x^2)>0.003 .
\]
This difference increases while $x$ increases and $w_m$ remains
negative. Once the weight is nonnegative no estimate is needed.
The count is consequently bounded above by the sum of the
numbers of positive integers below $3.78l$ and $3.15l$,
which proves the second line of \eqref{stripcounts}.

\paragraph{Plate.}
Use the twice integrated Legendre polynomials from
Section~\ref{recttest} and set
\[
 v=13F_2+6F_4+2F_6,\quad
 u_1=41F_3-F_5+2F_7,\quad
 v_1=-5F_2-85F_4+36F_6-8F_8 .
\]
The leading principal minors of $166M_0-E_{x^2}$ on each list
strictly exceed the entries in the last two columns of the table
\[
\begin{array}{c|c|cc}
 x&\text{list}&\text{order one}&\text{order two}\\\hline
 3.4&v&0.34&\\
 2.75&u_1&0.82&\\
 0.87&v,v_1&160&31
\end{array}.
\]
These numbers follow by integrating polynomials with $3.14159$
in place of $\pi$, which decreases the form. One may use
$P_n(2u-1)=\sum_{i=0}^n(-1)^{n-i}\binom ni\binom{n+i}i u^i$.
The inequalities persist for smaller $x$ by monotonicity of
$E_{x^2}$. The middle polynomial is odd about the midpoint and
the other two are even, so their two parity spaces are orthogonal.

Use the actual longitudinal clamped beam modes to avoid the
loss from imposing two end conditions on each polynomial.
Their wavenumbers are at most $\pi(n+.51)/l$, $n=1,2,\dots$.
Indeed the equation on the unit interval is $\cosh z\cos z=1$.
For odd $n$ there is a root between $\pi(n+.5)$ and $\pi(n+.51)$,
since $\cosh(1.51\pi)\sin(.01\pi)>1$. For even $n$ there is one
between $n\pi$ and $\pi(n+.5)$. These intervals are disjoint.

In any initial mass-orthonormal beam basis let $D$ be the diagonal
of squared wavenumbers divided by $\pi^2$ and let $G$ be the
first-derivative Gram matrix divided by $\pi^2$. Bessel's
inequality for the second derivatives gives $G^2\le D^2$.
Hence $G\le D$. Indeed a positive eigenvalue $c$ of $G-D$ with
unit eigenvector $u$ would give
$\|Gu\|^2=\|Du+cu\|^2>\|Du\|^2$.
Replacing $G$ by $D$ in the tensor plate energy increases the
form, since the other factor of the cross term is positive
semidefinite. The resulting form splits into the transverse
forms $E_y$ at the diagonal entries $y$ of $D$.
Consequently the plate count is at least
\begin{equation}\label{beamcount}
 \lfloor3.4l-.51\rfloor+\lfloor2.75l-.51\rfloor+
 \lfloor.87l-.51\rfloor>7.02l-4.53 .
\end{equation}
A negative floor may simply be discarded.

Since $10.6\cdot15.7>166$, the reversal holds for every integer
$6.94l\le j\le7.02l-3.53$, by integrality. Taking $l=j/6.94$
works for $j\ge307$. For the remaining short range $211\le j\le306$
we keep the fractional parts. Given a list $c$ of positive numbers,
write $l_j(c)$ for the $j$th smallest of all $n/c_i$ with
$1\le n\le j$, counting multiplicities. Set
\[
 l=\min\{l_j(3.099,2.57,1.265),\,l_j(3.78,3.15)\}.
\]
For each list fewer than $j$ pairs satisfy $n<c_i l$.
The first list bounds the three membrane cutoffs from above and
the second bounds the two buckling cutoffs. Substitution of the
96 rational lengths in \eqref{beamcount} gives a sum of floors
at least $j$ in each case.

All the strict reversals persist under smooth strictly convex
inner approximation, simultaneously for any given finite list
on the same domain. This proves the negative signs in
Theorem~\ref{cvx}. To see the other two signs, stretch the second
coordinate on any one of the convex examples. Before stretching
we may normalize the maximum horizontal chord length to one.
For the examples used here the domain lies between two vertical
lines a unit distance apart and contains a rectangle of width
arbitrarily close to one and positive height. Thus for fixed $j$
the normalized membrane value tends to one by inclusion.
Slicing across the width gives $\La_j/\pi^4\ge81/16$ by the
beam bound in Section~\ref{boxes}. Inside any such rectangle
use $1-\cos(2\pi x)$ rescaled to its width times $j$ disjoint
longitudinal bumps dilated with its height. First let the stretching factor tend to infinity, then let the width approach one. This gives
$\limsup\sg_j/\pi^2\le4$. The sign is therefore positive after
a sufficiently large finite stretch. A single sufficiently close
smooth strictly convex inner approximation and its stretch
retain both endpoint signs. Continuity along the affine
deformation gives equality.

\section{Complementary components in dimensions three and four}\label{boxes}
We seek a ball $A$ and a flatter component $B$. In units of
$\pi^2,\pi^2,\pi^4$ for $L,T,H$, respectively, our choices are
\[
\begin{array}{c|ccc}
 d & L/\pi^2 & T/\pi^2 & H/\pi^4\\ \hline
 3 &25/16&3.83&5.97\\
 4 &44/25&3.72&6.54
\end{array}
\]
Each row has $LT>H$. The requirements on the ball are
$\la_1\ge L$, $\sg_2\ge T$, $\La_1\le H$. The other component
must satisfy $\la_2\ge L$, $\sg_1\ge T$, $\La_1\le H$.

\subsection{Ball data}
Write $j_{\nu,l}$ for the $l$th positive zero of $J_\nu$.
For a unit ball in dimension $d$ put $\nu=d/2-1$ and
\begin{equation}\label{abc}
 a=j_{\nu,1}^2,\qquad b=j_{\nu+1,1}^2,\qquad c=j_{\nu+2,1}^2 .
\end{equation}
The first two membrane values are $a,b$ and the first two buckling
values are $b,c$ \cite[\S3]{BLPS}. Indeed the buckling solution
of spherical degree $l$ is a linear combination of $r^l$ and
$r^{-\nu}J_{\nu+l}(\sqrt\sg\,r)$. The clamped conditions give
$J_{\nu+l+1}(\sqrt\sg)=0$. Adjacent orders interlace, which
gives the stated ordering in both problems.

The elementary root bounds needed below are
\[
 j_{1,1}>3.83,\qquad j_{3/2,1}>4.49,\qquad
 j_{5/2,1}>5,\qquad j_{3,1}>6 .
\]
For each pair $(\alpha,x)$ in this display and for $(2,5)$ the rational sum
$\sum_{l=0}^9(-x^2/4)^l/(l!(\alpha+1)\cdots(\alpha+l))$
is positive, with the empty product equal to one. This is a lower
bound on the normalized Bessel series by the alternating tail.
The first root is greater than $\alpha$ by the radial energy
with potential $\alpha^2/r^2$ on $(0,1)$ and measure $r\,\dd r$.
Consecutive roots are more than $\pi$ apart by interval
Poincar\'e applied to $\sqrt r J_\alpha(r)$, whose equation has
coefficient $1-(\alpha^2-1/4)/r^2<1$. Since $x<\alpha+\pi$,
positivity excludes a root before $x$. All decimal comparisons
below can use $3.14159<\pi<3.14160$.

In dimension three take radius $4/5$. Then $\la_1=L$ and
$\sg_2>25(5/4)^2>T$. The radial clamped plate equation on the unit
ball has a root $\pi<z<5\pi/4$ of $\tan z=\tanh z$, by comparison
at the endpoints. Indeed the regular modes are linear combinations
of $\sin(zr)/r$ and $\sinh(zr)/r$. Hence
$\La_1/\pi^4<(5/4)^4(25/16)^2<5.97$.
In dimension four take radius $3.83/\sqrt L$. The root bounds give
$\la_1>L$ and $\sg_2>36L/3.83^2>T$.
On the unit ball the trial $(1-r^2)^2(1-2r^2/5)$ gives
$E/M=10416/23$. Thus $\La_1/\pi^4\le
(10416/23)(44/25)^2/3.83^4<6.54$ after scaling.

\subsection{The three-dimensional box}
Take $z=9/80$ and $B=(0,1)\times(0,1/\sqrt z)^2$.
Its second membrane value is $(1+5z)\pi^2=L$.
For $f_h(x)=x^2(1-x)^2(1+h x(1-x))$ on the unit interval, direct
integration gives the pairs of derivative quotients
\[
 \left(\frac{\norm{f'_h}^2}{\norm{f_h}^2},
       \frac{\norm{f''_h}^2}{\norm{f_h}^2}\right)
 =\begin{cases}
  (s,u)=(5798/473,21528/43),& h=1/2,\\
  (g,v)=(5538/499,298584/499),&h=-3/2 .
 \end{cases}
\]
Use the first function along the short edge and the second along
both long edges, rescaled to their lengths. Its plate quotient is
$u+2z^2v+4zsg+2z^2g^2<5.96\pi^4$.

For buckling a bound on the infinite slab would lose too much.
We first impose clamping in the short direction and then use a
long direction to control the few remaining negative coefficients.
Write $m,n,p$ for the three sine indices and set
\[
 k=n^2+p^2,\qquad w_m(k)=(m^2+zk)(m^2+zk-3.83).
\]
Only $m=1$ can have negative weight. The odd derivative constraint
$\sum_{m\ {\rm odd}} m u_{mnp}=0$ and Cauchy--Schwarz give
\begin{align}
 \sum_m w_m(k) u_{mnp}^2&\ge h(k)u_{1np}^2,\label{h}\\
 h(k)&=w_1(k)+
 \left(\sum_{\substack{3\le m\le19\\m\ {\rm odd}}}
    \frac{m^2}{w_m(k)}+\frac{1}{40(1-3.83/441)}\right)^{-1}.
 \nonumber
\end{align}
Indeed for $m\ge21$ we have $w_m\ge(1-3.83/441)m^4$,
and the odd reciprocal squares from 21 on sum to at most $1/40$.
Substitution for all $k$ with $w_1(k)<0$ gives the bounds
\[
\begin{array}{c|rrrrrrrrr}
 k&2&5&8&10&13&17&18&20&25\\ \hline
 h(k)>&.008&-.143&-.069&.106&.554&1.50&1.80&2.47&4.59
\end{array}.
\]
For $(n,p)=(2,1),(2,2)$ use the even constraint in $n$.
The cost $\sum_{n\ge4,\ n\ {\rm even}} n^2/h(n^2+p^2)$ is at most
\[
 \frac{16}{h(16+p^2)}+\frac{36}{h(36+p^2)}
     +\frac{1}{14 z^2(1-(3.83-1-zp^2)/(64z))}<24.
\]
For the tail we used $h\ge w_1$ and telescoped from $8$.
Consequently the positive terms on each line contribute at least
$(4/24)u_{12p}^2$. Interchange $n,p$ for $(1,2)$. The three
positive tails are disjoint and $4/24>0.143$. This proves
$\sg_1(B)\ge T$.

\subsection{The four-dimensional cylinder}
Let $B=(0,1)\times B^3_{\sqrt{8/3}}$, where $B^n_r$ denotes the
$n$-ball of radius $r$. Its second membrane value divided by
$\pi^2$ is $\min\{4+3/8,1+(3/8)j_{3/2,1}^2/\pi^2\}>44/25$.
Use $f_{1/2}$ in the first coordinate and $(1-r^2)^2$ on the unit
three-ball, scaled to the cross-section. The latter has derivative
quotients $11,495/2$ before scaling. The product gives
\[
      \La_1(B)\le u+2(3/8)s\cdot11+(3/8)^2(495/2)<6.54\pi^4 .
\]

For the lower bound use the slab $(0,1)\times\R^3$. The exact
minimization for unbounded cylinders is studied in
\cite[Theorems 1.1 and 1.2]{ACNT}. The following short estimate
suffices. Extend by zero and Fourier transform in the last three
variables. For a nonzero clamped fibre $v$ let
$P=\norm{v'}^2/(\pi^2\norm v^2)$ and
$Q=\norm{v''}^2/(\pi^4\norm v^2)$.
Then $P\ge1$, $Q\ge4P$ by periodic Wirtinger on $v'$, and
$Q\ge81/16$. For the last assertion the clamped beam equation
is $\cosh x\cos x=1$. There is no positive root up to $3\pi/2$,
since $\tan x>\tanh x$ on $(0,\pi/2)$ and then $\cos x\le0$.
For squared transverse frequency $\pi^2 y$ the buckling quotient
in units of $\pi^2$ is
\[
        P+y+\frac{Q-P^2}{P+y}.
\]
If $P\ge2$, the numerator after subtracting $4$ and clearing
the denominator is $Q-4P+(2P-4)y+y^2\ge0$. For $1\le P\le2$
the quotient is at least
$2\sqrt{Q-P^2}\ge 2\sqrt{81/16-(81/64)^2}>3.72$,
using the intersection of the two lower bounds for $Q$.
Integration proves the required bound. Both $B$'s in this section
can now be smoothed from inside, preserving the lower bounds and
the strict upper bounds.

\section{A pair of balls and a capacity term}\label{higher}
For large $d$ we need two components with very close first plate
eigenvalues. We enlarge one of two identical balls until its second
membrane value reaches the first value of the other. Small holes
then allow us to raise its buckling load while controlling the cost
in plate energy. We give the estimates for $d\ge4$, using the
cylinder above in dimension four when prescribing the topology.

\subsection{A dimension-independent choice of thresholds}
Keep $a,b,c$ from \eqref{abc}. Write $A=B^d_1$,
$r=b/a$, $\theta=d/(d+2)$ and $\tau=\theta r^2$. We claim
in all dimensions $d\ge2$ that
\begin{equation}\label{ball}
           \La_1(A)\le\theta b^2=\tau a^2<ac .
\end{equation}
Let $v$ be the radial Neumann mode at eigenvalue $b$, normalized
by $v(1)=1$. The radial equation gives $\int_A v=0$ and
$\int_A v^2=|\partial A|/2$. For the latter identity integrate
the equation against $x\cdot\nabla v$, using $\nabla v=0$
on the sphere and $\int_A|\nabla v|^2=b\int_A v^2$.
The clamped displacement $v-1$ has quotient $\theta b^2$.

For the strict comparison, let $a_n^*$ be the first membrane
eigenvalue of the unit $n$-ball. Its positive radial ground state
$f$ satisfies
\[
   -f'(s)/s=a_n^*s^{-n}\int_0^s f(t)t^{n-1}\,\dd t
                      >a_n^* f(s)/n \qquad(0<s<1).
\]
Thus $-\Delta_{n+2}f>(1+2/n)a_n^*f$. Pairing with the positive
ground state in dimension $n+2$ gives
$c/b>(d+4)/(d+2)$ by taking $n=d+2$.
On the other hand $b/a\le1+4/d$. In dimension $d$, $x_i f$ is
orthogonal to $f$. Testing the ground state equation against
$x_i^2 f$ and expanding the square gives
\[
 (b-a)\int x_i^2 f^2\le
 \int |\nabla(x_i f)|^2-a\int x_i^2 f^2=\int f^2.
\]
Summing yields $(b-a)\int |x|^2 f^2\le d\int f^2$.
Integrating $\operatorname{div}(x f^2)$ and applying
Cauchy--Schwarz gives $d^2\int f^2\le4a\int |x|^2 f^2$.
These bounds yield \eqref{ball}.

Now assume $d\ge4$ and take $U=B^d_{\sqrt r}$. Then $\la_2(U)=\sg_1(U)=a$ and
$\La_1(U)\le\theta a^2$. Suppose we replace the clamped energy
on $U$ by $E+q a^2 M$ with $q>0$. The first plate value is at
most $(\theta+q)a^2$, whereas the first buckling value is at least
$a F(q)$, where
\[
      F(q)=\min_{y\ge1}(y+q/y)=
      \begin{cases}1+q,&q\le1,\\ 2\sqrt q,&q\ge1.\end{cases}
\]
Indeed $y=E/(aG)\ge1$ and $EM\ge G^2$. At $q_0=\tau-\theta>0$
we have $F(q_0)>\tau$. For $q_0\le1$ this follows from $\theta<1$.
Otherwise $\tau>1+\theta>2-2\sqrt{1-\theta}$ and
\[
 \tau\le\frac{(d+4)^2}{d(d+2)}<2+2\sqrt{1-\theta}.
\]
The upper bound is below $2$ for $d\ge7$ and the last strict
inequality follows by squaring for $4\le d\le6$.
It follows that $\tau^2<4(\tau-\theta)$. Choose $0<q<q_0$ close
enough to retain $F(q)>\tau$. We may take
\begin{equation}\label{ht}
 L=a,\qquad H=\tau a^2,\qquad \tau a<T<\min(c,aF(q)).
\end{equation}

\subsection{Realizing the added mass by clamped holes}
The capacity term for biharmonic equations in perforated domains
has been studied by Huang \cite{Huang}. We include a proof for the
particular periodic array, to justify the lower bound with gradient
mass and the upper bound with displacement mass at the same scale.

\begin{lemma}\label{holes}
Let $U$ be a ball, $d\ge4$, and $\gamma>0$. There are smooth
domains $U_\eps$ obtained by deleting finitely many disjoint
closed interior balls such that
\begin{align*}
 \limsup_{\eps\to0}\La_1(U_\eps)&\le\La_1(U)+\gamma,\\
 \liminf_{\eps\to0}\sg_1(U_\eps)&\ge
       \inf_{0\ne v\in H^2_0(U)}\frac{E[v]+\gamma M[v]}{G[v]} .
\end{align*}
\end{lemma}
\begin{proof}
Use all closed mesh cubes of side $\eps$ contained in $U$.
At each centre remove a ball of radius $\delta$, to be chosen.
Write $\rho=\eps/4$, $s_d=|\mathbb S^{d-1}|$, and $s$ for distance
from the centre. On $\delta<s\le\rho/2$ take the radial function
\[
 w(s)=
 \begin{cases}
 \displaystyle\frac{\log(s/\delta)-1/2+\delta^2/(2s^2)}{D},
   & d=4,\quad D=\log(\rho/\delta)-1/2,\\[4pt]
 \displaystyle 1-\frac{d-2}{2}(\delta/s)^{d-4}
                 +\frac{d-4}{2}(\delta/s)^{d-2},&d>4 .
 \end{cases}
\]
Choose $\delta$ by
\[
   4s_4/D=\gamma\eps^4\quad(d=4),\qquad
   s_d(d-2)^2(d-4)\delta^{d-4}=\gamma\eps^d\quad(d>4).
\]
In either case $\delta=o(\eps)$. Extend by zero in the hole,
since $w(\delta)=w'(\delta)=0$. On the outer annulus multiply
$w-1$ by a fixed smooth cutoff in $s/\rho$ equal to one up to
$1/2$ and zero near $1$. Set the resulting $w_\eps$ equal to
one elsewhere. Then $w_\eps-1\in H^2_0(U)$.

In the inner annulus $\Delta w$ is $2s^{-2}/D$ in dimension
four and $(d-2)(d-4)\delta^{d-4}s^{2-d}$ in higher dimensions.
Define $f_\eps$ by the classical $\Delta^2 w_\eps$ on the outer
annuli and by zero elsewhere. This definition excludes the
distribution supported on the boundaries of the holes. On each
outer annulus its integral is $\gamma\eps^d$, by the flux of
$-\partial_s\Delta w$ at the inner rim. Derivatives of order $l$
of $w-1$ there are $O(\eps^{4-l})$ for $0\le l\le4$.
Thus $f_\eps$ is uniformly bounded and Riemann sums give
$f_\eps\rightharpoonup^*\gamma$ in $L^\infty(U)$.

Rescaling the cells and using bounded convergence gives
$w_\eps\to1$ in $L^2(U)$. Integrating twice in the punctured
cells gives $E[w_\eps]=\int f_\eps w_\eps$.
Both boundary terms vanish at each hole because $w_\eps$ is
clamped there, and $\Delta w_\eps$ vanishes near the outer end.
Consequently $w_\eps\to1$ strongly in $H^1(U)$ and weakly in
$H^2(U)$.

Let $v_\eps\in H^2_0(U_\eps)$ converge weakly after zero extension
in $H^2_0(U)$ to $v$. For $\phi\in C_c^\infty(U)$ we have
\begin{equation}\label{correct}
 \int_U\Delta(w_\eps\phi)\Delta v_\eps
 \longrightarrow\int_U\Delta\phi\,\Delta v+\gamma\int_U\phi v .
\end{equation}
Indeed in $\int\Delta w_\eps\,\phi\Delta v_\eps$ replace
$\phi\Delta v_\eps$ by $\Delta(\phi v_\eps)$. The difference
$2\nabla\phi\cdot\nabla v_\eps+v_\eps\Delta\phi$ converges
strongly in $L^2$ by compactness in $H^1$. Its pairing with
$\Delta w_\eps\rightharpoonup0$ therefore tends to zero. Integration by parts twice now
gives $\int f_\eps\phi v_\eps$, as both traces of $\phi v_\eps$
vanish at every hole. The terms involving $w_\eps\Delta\phi$
and $2\nabla w_\eps\cdot\nabla\phi$ follow by strong $H^1$
convergence of $w_\eps$.

Taking $v_\eps=w_\eps\phi$ in \eqref{correct} gives energy
convergence to $Q[\phi]=E[\phi]+\gamma M[\phi]$, hence the plate
upper bound by density. For general $v_\eps$, expand
$E[v_\eps-w_\eps\phi]\ge0$ and take the supremum of
$2Q(v,\phi)-Q[\phi]$ over $\phi$, where $Q(v,\phi)$ denotes the
polarization. This gives $\liminf E[v_\eps]\ge Q[v]$.
Along any bounded subsequence of the first buckling values take
minimizers with $G[v_\eps]=1$. Compactness preserves that
normalization and gives the asserted lower bound.
\end{proof}

Use $\gamma=qa^2$ and fix $\eps$ sufficiently small. Equations
\eqref{ball} and \eqref{ht} and Lemma~\ref{holes} give the desired
bounds on $A$ and $B=U_\eps$. For the membrane we used only
$\la_2(B)\ge\la_2(U)$.

\subsection{Opening holes in dimensions at least five}
We now replace $B$ by a smooth subdomain with ball closure while
retaining $\La_1(B)<H$. The two lower bounds persist by inclusion.
Fix a smooth compactly supported trial with quotient below $H$.
Join the holes individually to the exterior by disjoint smooth
arcs, normal at their ends, avoiding all other holes. Such arcs
can be drawn successively by general position since $d>2$.

A smooth arc has zero $H^2$ capacity here. To see the critical case,
extend each arc a little past both ends and use tubular coordinates
on the portion meeting the trial support. In normal dimension
$n=d-1\ge4$, use a cutoff which vanishes for normal radius
$s\le h^2$, is one for $s\ge h$, and interpolates by a smooth
function of $\log(s/h^2)/|\log h|$. Derivatives of orders $l=1,2$
are $O(s^{-l}/|\log h|)$ there, with bounded coordinate changes.
The squared second derivative cost is bounded by a constant times
\[
             |\log h|^{-2}\int_{h^2}^h s^{n-5}\,\dd s=o(1).
\]
The lower-order errors also vanish. Thus a trial of quotient below
$H$ can be supported on a compact set $K$ avoiding all arcs and holes.

For precision, one can produce the required smooth subdomain by an
ambient isotopy. In disjoint neighborhoods of the holes and arcs
disjoint from $K$, shrink each closed hole by a radial flow,
then transport the small ball along its arc to a point outside
$\overline U$. Use a time-dependent vector field equal to the
velocity of the centre on a neighborhood of the moving small ball,
cut off in a slightly wider tube. Make the exit portion straight
along the outward normal, with nonnegative outward velocity on
$\partial U$ and support away from $\partial U$ at all earlier
stages. Its flow $\Phi$ carries exterior points to exterior points
and fixes $K$. Taking the balls small enough that their final
closures miss $\overline U$, we obtain
$K\subset\Phi^{-1}(U)\subset B$. This inverse image has smooth
ball closure and contains the trial. No uniform capacity estimate
in the number of holes is needed.

\section{Completion of the comparison results}
The constructions now give the counts of Section~\ref{joining}.
In the plane take a sufficiently large inner approximation before
replicating it. In dimension three use the box, in dimension four
the cylinder, and in dimension at least five the domain obtained by
opening the holes. The strict product margins survive
Lemma~\ref{join}, simultaneously at all indices in the finite
block. This proves \eqref{block} and the mixed comparisons
obtained from the counts. In the plane Section~\ref{pad} uses
$\min(i,k)-1$ copies of $D$ or $D_*$ and $|i-k|$ further
components, also when one index is one. Hence it supplies
$i+k-2$ low plate modes in all cases.

For the positive sign at a prescribed index $j$, start with $j$
identical balls. At index $j$ the three values are the first values
of one ball, so \eqref{mixed} with $i=k=1$ gives the strict positive
sign. Join the balls as above. Finally any two smooth domains with
closures diffeomorphic to a closed ball can be joined by a continuous
family of smooth embeddings of the ball, up to parametrization.
Indeed for such an embedding $f$ first translate by $-f(0)$, then
use $(f(tx)-f(0))/t$ down to $t=0$, where the limit is $Df(0)x$
in $C^2$. The latter ellipsoid deforms to a ball by positive
definite linear maps. Pullback to the ball makes the three forms
continuous in operator norm on their respective Sobolev spaces,
with uniform local coercivity for the energy forms and relative
mass bounds by change of variables. Min--max gives continuity of
the eigenvalues, including at crossings. The intermediate value
theorem gives the zero sign and finishes Theorem~\ref{main}.

\section{The sign on a fixed domain}\label{weyl}
The order of the boundary terms now decides the sign. We state
precisely the inputs to this deduction. First suppose the regular
periodic billiard states have measure zero on the inward collision
section, for every positive iterate. A regular flight uses the first
subsequent contact, with transverse endpoints and no intermediate
contact.

Count $\sqrt{\la_j},\sqrt{\sg_j},\La_j^{1/4}$ below $R$.
For the respective counts $N_D,N_B,N_P$ we use
\begin{equation}\label{counts}
 N_\bullet(R)=a_d V R^d-a_m S\,\beta_\bullet R^m+o(R^m),
 \qquad
 (\beta_D,\beta_B,\beta_P)=
 \left(\tfrac14,\tfrac14+b_d,\tfrac14+e_d\right).
\end{equation}
The first is Ivrii's scalar law \cite{Ivrii}. The second is
\cite[Theorem 1.1]{WP}, with gradient mass and parameter cutoff
$R^2$. For the third use the Dirichlet plate coefficient
\cite[(3.14) and Theorem 3.4, (3.19)]{BPS}. In particular it is
the fourth root of the plate value that shares the frequency
cutoff of the first two problems.

Here is how the dynamical conditions in these inputs agree for
smooth Euclidean domains. On the unit energy surface the
Hamiltonians $|\xi|^2$ and $|\xi|^4$ give the same straight
segments up to time scale. For tangential length $t<1$ the plate
normal roots are $\pm\sqrt{1-t^2}$ and
$\pm i\sqrt{1+t^2}$. There is only one outgoing real branch,
with specular reflection. The evanescent solution does not
generate a second billiard path. For the nonblocking condition
of \cite{BPS} we must exclude a positive measure of trajectories
ending at a tangency or in a finite-time accumulation of contacts.
The image of the boundary unit tangent bundle times a time
interval under straight flight has dimension at most $2d-2$,
hence zero flow measure. Every regular departure leading to a
tangency has a whole positive-length open flight in this image.
The suspension formula, with flux factor $|\nu\cdot v|$,
therefore gives zero section measure for these departures.
Invariance of the finite section measure excludes tangencies
at any finite step. Almost every state returns infinitely often
to some set where the flight length is at least $1/n$, by recurrence on these
sets. Thus finite-time accumulation is negligible. Suspending
the section by the flight length transfers nullity of the
periodic sets to the flow. These are the same regular
itineraries as in \cite[\S2]{WP}. For arbitrary smooth bounded
Euclidean domains the periodic-set assumption follows from
\cite[Theorem A]{PW}. This last step and the buckling law are
inputs from preprints. The deduction under the stated dynamical
hypothesis uses only the latter of these two preprints.

For a count in \eqref{counts} evaluate it at
$R=x_j+C\beta_\bullet\pm\eta$ for fixed $\eta>0$. The difference
from $j$ is $\pm d a_d V\eta x_j^{d-1}+o(x_j^{d-1})$.
Squeezing and then letting $\eta\downarrow0$ gives the ordered
frequency $x_j+C\beta_\bullet+o(1)$, even at multiple eigenvalues.
Taking the indicated powers yields
\[
 \La_j-\la_j\sg_j
 = C(4\beta_P-2\beta_D-2\beta_B)x_j^3+o(x_j^3).
\]
The comparison is particularly simple in integral form. Integration
by parts followed by a beta integral gives
\[
 b_d=\frac m\pi\int_0^1 t^{m-1}\arccos t\,\dd t,\qquad
 2e_d=\frac m\pi\int_0^1 t^{m-1}\arccos(t^2)\,\dd t .
\]
Since $t^2<t$ in the open interval, this proves
Theorem~\ref{eventual}.

The least index of a reversal among smooth strictly convex planar
domains now lies between $2$ and $5$. In dimensions $d\ge3$ it
would be interesting to decide whether convex domains admit
reversals at arbitrarily large indices.

\subsection*{Finite verification}
The accompanying program checks the planar constraints and trial
forms, all the finite rectangle and curved-side tests, the strip
inequalities and the arithmetic for the box, cylinder and balls.
It checks the cut endpoints and the boundary degrees of freedom
span by span. All certificates use integer and rational arithmetic.
The rounded eliminations give one-sided bounds or produce vectors
tested again in the original form. The program substitutes the
tail estimates proved here. The arguments for arbitrary dimension,
domain approximation, capacity and the asymptotic laws are analytic.
Finite checks of the dimension and flux formulas and a numerical
quadrature diagnostic for the two boundary integrals supplement
these arguments.

\subsection*{Author contributions and use of AI}
\begingroup\raggedright\hyphenpenalty=10000
Peiwei Wu and Qian Peng conceived the research program, shaped the mathematical framework and proof strategy, and take responsibility for the content of the paper. An AI assistant (Antigravity and Codex) contributed to proof exploration, verification scripting, and manuscript drafting.
\par\endgroup


\begingroup
\small
\begin{thebibliography}{99}
\raggedright
\setlength{\itemsep}{3pt}
\bibitem{ACNT}
P. Acampora, E. Cristoforoni, C. Nitsch and C. Trombetti,
\emph{On the buckling eigenvalue of unbounded cylinders},
\arx{2607.15981} (2026).

\bibitem{AW}
N. Aronszajn and A. Weinstein,
\doi{10.1073/pnas.27.3.188}{Existence, convergence and equivalence in the unified theory of eigenvalues of plates and membranes},
Proc. Natl. Acad. Sci. USA \textbf{27} (1941), no.~3, 188--191.

\bibitem{AL}
M. S. Ashbaugh and R. S. Laugesen,
\href{https://www.numdam.org/item/ASNSP_1996_4_23_2_383_0/}{\emph{Fundamental tones and buckling loads of clamped plates}},
Ann. Scuola Norm. Sup. Pisa Cl. Sci. (4) \textbf{23} (1996), no.~2, 383--402.

\bibitem{BF}
D. Buoso and P. Freitas,
\doi{10.1007/s00526-025-03069-4}{Sharp inequalities and asymptotics for polyharmonic eigenvalues},
Calc. Var. Partial Differential Equations \textbf{64} (2025), no.~9, Paper No.~295.

\bibitem{BLPS}
D. Buoso, P. Luzzini, L. Provenzano and J. Stubbe,
\doi{10.1063/5.0069529}{On the spectral asymptotics for the buckling problem},
J. Math. Phys. \textbf{62} (2021), no.~12, 121501.
Numbering as in \arx{2104.11686}.

\bibitem{BP}
D. Buoso and E. Parini,
\doi{10.1142/S0219199720500443}{The buckling eigenvalue problem in the annulus},
Commun. Contemp. Math. \textbf{23} (2021), no.~4, 2050044.

\bibitem{BPS}
D. Buoso, L. Provenzano and J. Stubbe,
\href{https://arxiv.org/abs/1904.11877}{\emph{Semiclassical bounds for spectra of biharmonic operators}},
Rend. Mat. Appl. (7) \textbf{43} (2022), no.~4, 267--314.

\bibitem{DSZb}
G. Dai, Y. Sun and Y. Zhang,
\emph{Counterexamples to the buckling eigenvalue-ratio conjecture in every dimension},
\arx{2611.13018} (2026).

\bibitem{DSZp}
G. Dai, Y. Sun and Y. Zhang,
\emph{Counterexamples to the vibrating clamped plate eigenvalue ratio conjecture},
\arx{2611.17606} (2026).

\bibitem{Huang}
C. Huang,
\doi{10.3233/ASY-1997-153-401}{Homogenization of biharmonic equations in domains perforated with tiny holes},
Asymptot. Anal. \textbf{15} (1997), nos.~3--4, 203--227.

\bibitem{Ivrii}
V. Ya. Ivrii,
\doi{10.1007/BF01086550}{Second term of the spectral asymptotic expansion of the Laplace--Beltrami operator on manifolds with boundary},
Funct. Anal. Appl. \textbf{14} (1980), no.~2, 98--106.

\bibitem{LP}
M. Levitin and I. Polterovich,
\emph{Payne's conjecture for buckling eigenvalues of odd index},
\arx{2609.12235} (2026).

\bibitem{Payne}
L. E. Payne,
\doi{10.1512/iumj.1955.4.54016}{Inequalities for eigenvalues of membranes and plates},
J. Rational Mech. Anal. \textbf{4} (1955), no.~3, 517--529.

\bibitem{PW}
Q. Peng and P. Wu,
\doi{10.5281/zenodo.25514663}{Finite-order nondegeneracy and measure-zero periodic trajectories for smooth Euclidean billiards},
Zenodo preprint (2026).

\bibitem{Vej}
T. Vejchodsk\'y,
\doi{10.1016/j.cam.2018.02.034}{Flux reconstructions in the Lehmann--Goerisch method for lower bounds on eigenvalues},
J. Comput. Appl. Math. \textbf{340} (2018), 676--690.

\bibitem{WP}
P. Wu and Q. Peng,
\doi{10.5281/zenodo.25283919}{Sharp two-term Weyl laws for the no-slip Stokes and clamped buckling problems},
Zenodo preprint (2026).
\end{thebibliography}
\endgroup
\end{document}